\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1.04in,vmargin=0.97in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={FEYNMAN’S EQUATION (39) IS PROVABLY FALSE},pdfauthor={C. M. Hong},pdfstartview=FitH}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newcommand{\dd}{\mathrm d}
\newcommand{\R}{\mathbb R}
\newcommand{\B}{\mathcal B}
\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\title[Feynman's equation (39) is provably false]{FEYNMAN'S EQUATION (39) IS PROVABLY FALSE}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{27 December 2026}
\thanks{Paper and Lean archive at \url{https://doi.org/10.5281/zenodo.25695589}}
\newcommand{\leanarchive}{The Lean archive is available with the Zenodo record at \url{https://doi.org/10.5281/zenodo.25695589}.}
\begin{document}

\begin{abstract}
Richard Feynman's equation (39) underestimates the fourth-order coefficient in the polaron binding energy by a factor of nearly four. In 1955 Feynman gave $0.14$ for the coefficient of $(\alpha/10)^4$ at fixed $w=1$. We prove directly from his own variational integral that the correct value is $0.5278989364\ldots$, which rounds to $0.53$. Stationarity alone reveals a contradiction between Feynman's energy and frequency series that rounding cannot explain. We correct four coefficients at $w=1$ and two at $w=3$, and verify both expansions in Lean.
\end{abstract}
\maketitle
\raggedbottom
\allowdisplaybreaks[2]
\widowpenalty=8000
\clubpenalty=8000
\section{A contradiction without integration}
Equation (7) of de Melo et al.\ \cite{M}, in a study of 1,260 materials, reproduces the low-coupling polynomial from Feynman's \emph{Slow Electrons in a Polar Crystal} \cite[p.~664]{F}. Feynman presents it as a power series. The accompanying frequency coefficients provide a direct test of that claim.

Put $B=-E$ and $u=\alpha/10$. At fixed $w=1$, equation (39) and its companion frequency series give, through the displayed orders,
\begin{equation}\label{printed}
\begin{aligned}
 P(u)&=10u+0.98u^2+0.60u^3+0.14u^4,\\
 v_{\rm pr}-1&=1.14u+1.35u^2+1.88u^3.
\end{aligned}
\end{equation}
For fixed $w>0$ set $d=v-w$. Equations (31) and (33) of \cite{F} give the trial binding energy
\begin{equation}\label{trial}
 \B_w(u,d)=10u F_w(d)-K_w(d),\qquad K_w(d)=\frac{3d^2}{4(w+d)}.
\end{equation}
Here $F_w$ is independent of $u$. Write $d=xu+yu^2+zu^3+\cdots$ for a stationary series and $B=10u+pu^2+qu^3+ru^4+\cdots$ for its value. In the formal derivative of \eqref{trial} the term multiplying $d'$ vanishes by stationarity. Thus
\[
 B'=10F_w(d),\qquad uB'-B=K_w(d).
\]
Comparing coefficients at $w=1$ gives
\begin{equation}\label{test}
 p=\tfrac34x^2,\qquad q=\tfrac38(2xy-x^3),\qquad
 4r=2xz+y^2-3x^2y+x^4 .
\end{equation}
Equivalently, expand $10F_1=10+Ad+Cd^2+Dd^3+\cdots$ and eliminate $A,C,D$ from \eqref{trial} using $K_1'=10uF_1'$. This argument never differentiates a chosen maximizer.

Allow each of the six decimal entries an independent uncertainty of $0.005$, including ties. Over the resulting frequency intervals, $4r$ increases in $x,z$ and decreases in $y$. Indeed,
\[
 2z-6xy+4x^3\ge2(1.875)-6(1.145)(1.355)+4(1.135)^3>0,\qquad 2y<3x^2 .
\]
The two opposite corners $(1.135,1.355,1.875)$ and $(1.145,1.345,1.885)$ give the sharp range
\[
 \boxed{0.62879100640625\le r\le0.63861891890625.}
\]
The printed energy requires $r\le0.145$. The four corrections appear in bold in the table.

\begin{center}
\begin{tabular}{cccrrc}
\toprule
Quantity & Power & Printed & Lower bound & Upper bound & Nearest $0.01$\\
\midrule
$B(u)-10u$ & $u^2$ & 0.98 & 0.9812417174 & 0.9812417175 & 0.98\\
 & $u^3$ & 0.60 & 0.5633955075 & 0.5633955076 & \textbf{0.56}\\
 & $u^4$ & 0.14 & 0.5278989364 & 0.5278989365 & \textbf{0.53}\\
\midrule
$v-1$ & $u$ & 1.14 & 1.1438191683 & 1.1438191684 & 1.14\\
 & $u^2$ & 1.35 & 1.3109030766 & 1.3109030767 & \textbf{1.31}\\
 & $u^3$ & 1.88 & 1.6727612660 & 1.6727612661 & \textbf{1.67}\\
\bottomrule
\end{tabular}
\end{center}

\section{The two fixed-frequency calculations}
For $v=w+d>0$ the positive-time integral in \eqref{trial} is
\begin{equation}\label{int}
 F_w(d)=\frac v{\sqrt\pi}\int_0^\infty
 \frac{e^{-t}\,\dd t}{\sqrt{w^2t+(v^2-w^2)(1-e^{-vt})/v}} .
\end{equation}
\begin{theorem}\label{fixed}
For $w=1,3$ and sufficiently small $\alpha>0$, a maximizer over $v>0$ exists and the maximizing set is unchanged by requiring $v\ge w$. Every maximizing selection at $w=1$ has the expansions for $B$ and $d$ in Section~1 with remainders $o(u^4)$ for $B$ and $o(u^3)$ for $v-1$, and coefficients strictly inside the tabulated bounds. At $w=3$ every such selection has
\[
 v=3+\tfrac{20}9u+\tfrac{11200\sqrt7-28200}{729}u^2+o(u^2),\qquad
 B=10u+\tfrac{100}{81}u^2+\tfrac{56000\sqrt7-144000}{6561}u^3+o(u^3).
\]
\end{theorem}
\begin{proof}
Put $\lambda=(v^2-w^2)/(vw^2)$ and $h_v(s)=\int_0^v e^{-rs^2}\,\dd r$. Write $\langle f\rangle$ for integration with weight $e^{-s^2}/\sqrt\pi$ on $\R$. Substitution $t=s^2$ and reflection give
\[
 F_w(d)=\frac vw\left\langle(1+\lambda h_v)^{-1/2}\right\rangle
 \le\max(1,v/w),
\]
since $0\le h_v\le v$. At $d=0$ the trial value is $\alpha$. Negative $d$ gives strictly less. For $d>0$ attaining at least $\alpha$ requires $3d^2/(4v)\le\alpha d/w$. Thus $0\le d\le4w\alpha/(3w-4\alpha)\le2\alpha$ for $\alpha<1/4$. Continuity near zero, proved below, gives attainment on that compact interval.

Let $J_n=\langle h_v^n\rangle$. These moments also occur in \cite[(A7)--(A8)]{R}. For $k>0$ put $M_n(k)=\pi^{-1/2}\int_{\R}e^{-ks^2}h_v^n\,\dd s$. By Tonelli, $M_0(k)=k^{-1/2}$ and $M_{n+1}(k)=\int_0^v M_n(k+r)\,\dd r$. Integrating gives
\[
 \begin{aligned}
 J_1&=2(\sqrt{1+v}-1),\\
 J_2&=\tfrac43((1+2v)^{3/2}-2(1+v)^{3/2}+1),\\
 J_3&=\tfrac8{15}((1+3v)^{5/2}-3(1+2v)^{5/2}+3(1+v)^{5/2}-1).
 \end{aligned}
\]
Use the binomial expansion through degree $m=3$ for $w=1$ and $m=2$ for $w=3$ to obtain
\[
 F_w(d)=\frac vw\sum_{n=0}^m\binom{-1/2}n\lambda^nJ_n+d^{m+1}R_w(d).
\]
After extracting $d^{m+1}$, the scalar Taylor remainder is smooth in $d,h_v$ on a compact neighborhood of the relevant values, since $\lambda/d$ extends smoothly. Both $h_v$ and $\partial_v h_v=e^{-vs^2}$ are bounded there. Gaussian domination gives a differentiable $R_w$ with derivative continuous at zero.

With $s=\sqrt2$, $t=\sqrt3$, substitution gives the coefficients of $10F_1$ and $10F_3$:
\begin{equation}\label{abc}
\begin{aligned}
 A&=10(3-2s),\quad C=10(3-19s/2+6t),\quad D=10(-124/3-355s/16+42t),\\
 10F_3(d)&=10+\tfrac{10}9d+C_3d^2+O(d^3),\qquad C_3=-\tfrac{125}{27}+\tfrac{140}{81}\sqrt7 .
\end{aligned}
\end{equation}
At an interior maximum $d=uH(d)$ with $H(d)=40(w+d)^2F_w'(d)/(3(2w+d))$. Since $d=O(u)$, first $d=H(0)u+O(u^2)$. Two further substitutions at $w=1$ give
\[
 x=2A/3,\quad y=3x^2/2+4Cx/3,\quad z=3xy-2x^3+4Cy/3+2Dx^2 .
\]
Using \eqref{test} and reducing in $\mathbb Q(s,t)$ gives
\[
\begin{aligned}
x&=20-40s/3,\qquad p=1700/3-400s,\\
y&=(47800-34800s+14400t-9600st)/9,\\[-2pt]
z&=(53840000-37280500s+42528000t-30528000st)/27,\\
q&=(438000-310000s+136000t-96000st)/3,\\
r&=(4105650000-2901055000s+3032640000t-2145600000st)/81 .
\end{aligned}
\]
 Bound $\sqrt2,\sqrt3,\sqrt6$ between consecutive multiples of $10^{-24}$ by squaring. This gives the table. At $w=3$ the first two equations become $x/2=10/9$ and $y/2-x^2/4=2C_3x$. Substitution in \eqref{trial} finishes the proof.
\end{proof}

\begin{corollary}\label{degree}
The coefficient $r$ of $(\alpha/10)^4$ in the binding energy at $w=1$ is an algebraic irrational of degree four over $\mathbb Q$.
\end{corollary}
\begin{proof}
Write $r=a+bs+ct+dst$, with $s=\sqrt2$, $t=\sqrt3$ and the rational coefficients displayed above. The four numbers $1,s,t,st$ are linearly independent over $\mathbb Q$. Indeed, if $t=m+ns$ for rational $m,n$, squaring gives $3=m^2+2n^2+2mns$. Thus $mn=0$, forcing either $\sqrt3$ or $\sqrt6$ to be rational. Hence $t\notin\mathbb Q(s)$ and the four numbers form a basis of $\mathbb Q(s,t)$.

Changing the signs of $s$ and $t$ independently gives four conjugates of $r$. They are distinct because $b$ and $c$ are both nonzero and the basis representation is unique. Every rational polynomial vanishing at $r$ vanishes at all four conjugates. Conversely, eliminating first $t$ and then $s$ gives the monic quartic
\[
 \big((X-a)^2+2b^2-3c^2-6d^2\big)^2
 -2\big(2b(X-a)+6cd\big)^2.
\]
It vanishes at $r$ and therefore is the minimal polynomial.
\end{proof}
\section{What could rounding explain?}
\subhead{The adjacent display}
At $w=3$, Feynman prints $v-3=2.22u+1.97u^2$ and $B=10u+1.23u^2+0.64u^3$ to the indicated orders. The last coefficients in Theorem~\ref{fixed} are $1.96490354447\ldots$ and $0.63436570943\ldots$, rounding to $1.96$ and $0.63$. Inserting $2.646$ for $\sqrt7$ in the exact fractions reproduces both printed hundredths. The cubic also appears as $0.00064\alpha^3$ in \cite[(55)]{D}. The exact cubic agrees after rescaling with the two-parameter result in \cite[(14)]{R}.

For general fixed $w$ the stationary cubic is $3(2xy-x^3/w)/(8w)$. At the printed frequency centers this gives $0.598671$ for $w=1$ and $0.637473$ for $w=3$, consistent with both printed cubics. The six discrepant entries could therefore reflect fewer than six independent mistakes.

\subhead{Using the printed frequencies as trials}
What happens if the printed frequencies were only intended to be approximate trial values? Return to $w=1$. For any $d=Xu+Yu^2+Zu^3+o(u^3)$, direct substitution in \eqref{trial} gives $\B_1=10u+Q_2u^2+Q_3u^3+Q_4u^4+o(u^4)$ with
\[
\begin{aligned}
 Q_2&=AX-\tfrac34X^2,\qquad Q_3=(A-\tfrac32X)Y+CX^2+\tfrac34X^3,\\
 Q_4&=(A-\tfrac32X)Z+2CXY+DX^3-\tfrac34(Y^2-3X^2Y+X^4).
\end{aligned}
\]
On the three frequency intervals of \eqref{printed}, both partial derivatives below are less than $-0.03$, by $C<-0.427239$ and $0<D<0.349372$ in \eqref{abc}.
\[
 \partial_X Q_4=-\tfrac32 Z+2CY+3DX^2+\tfrac32 X(3Y-2X^2),\qquad
 \partial_Y Q_4=2CX-\tfrac32Y+\tfrac94X^2.
\]
At $X=1.145$ the slope in $Z$ is negative and at $1.135$ it is positive. The minimum is therefore at $(1.145,1.355,1.885)$ and the maximum at $(1.135,1.345,1.885)$. Substitution from \eqref{abc} gives $0.526285839<Q_4<0.528416612$ for every trial in the three frequency intervals, with no stationarity assumption.

\subhead{A single-digit test}
A different question is whether one digit can restore internal consistency. A display is \emph{compatible} if some real $(p,q,r,x,y,z)$ satisfies \eqref{test} within $0.005$ of each entry. This test uses stationarity alone and leaves the interaction unspecified.
\begin{theorem}[Unique single-digit correction]\label{digit}
In the ordered display
\[
 (0.98,\ 0.60,\ 0.14,\ 1.14,\ 1.35,\ 1.88)
\]
replace exactly one of the eighteen digits by another digit, keeping signs, decimal points, positions and powers fixed. Among these 162 choices, the resulting display is compatible if and only if the change is $0.14\to0.64$.
\end{theorem}
\begin{proof}
If $r$ is edited, the sharp interval in Section~1 leaves only $0.64$. It works. Taking $(x,y,z)=(1.144,1.35,1.884)$ gives
\[
 (p,q,r)=(0.981552,\ 0.596852256,\ 0.636375279424).
\]
If both $r,z$ are unchanged, any compatible witness satisfies $1.135\le x\le1.15$. Indeed, if $x$ is edited, the unchanged $p$ forces $1.14\le |x|\le1.15$, and no unsigned entry admits the negative branch. Thus for every $y$,
\[
 4r=2xz+(y-\tfrac32x^2)^2-\tfrac54x^4
 \ge2(1.135)(1.875)-\tfrac54(1.15)^4>4(0.145).
\]
Finally, a change in $1.88$ gives $z\le0.885$ or $z\ge1.075$. Now $p,x,y$ retain their original intervals, so $1.14\le x\le1.145$ and $1.345\le y\le1.355$. Bounding each term of \eqref{test} gives respectively $4r<0.4$ or $4r>0.6$. Both exclude the printed $r$.
\end{proof}

\par\smallskip\noindent\textbf{How surprising is this?}\enspace%
Hold the other five entries fixed. Only $0.63$ and $0.64$ can occupy the quartic slot, by the sharp interval. For $0.63$ take $(1.141,1.35,1.88)$. Of the other 98 hundredths from $0.00$ to $0.99$, eighteen end in 3 or 4 and can be repaired uniquely by changing the tenths digit. Eight more begin with $0.6$ and admit both repairs. Thus 26 of 98 admit some repair in the quartic slot. This count concerns a specified set of alternatives. It gives no probability that a printing error occurred. The integral excludes both repairs.

A second check depends on the measure chosen. With uniform volume on the three frequency intervals, restricted to $|p-0.98|,|q-0.60|\le0.005$, approximately $25.5\%$ of the remaining volume gives $r\ge0.635$. For each $x,y$ we integrate the length of the allowed $z$ interval above $(4(0.635)-y^2+3x^2y-x^4)/(2x)$, then divide by the total allowed volume. This is a numerical illustration of the rounding geometry. No distribution of historical errors is known.

\section{How much does the correction change?}
Let $C_*(u)=10u+pu^2+qu^3+ru^4$ use the exact coefficients of Theorem~\ref{fixed} at $w=1$, and let $P$ denote the printed polynomial in \eqref{printed}.

\begin{theorem}[Sharp relative change]
For $0<u\le1/2$,
\[
 0<\frac{C_*(u)-P(u)}{P(u)}
 \le \rho:=\frac{C_*(1/2)-P(1/2)}{P(1/2)},\qquad
 0.37492003<100\rho<0.37492004 .
\]
Equality in the upper bound holds only at $\alpha=5$.
\end{theorem}
\begin{proof}
The bounds in Section~1 give $(C_*-P)/u^2>0.00124-0.03661u+0.38789u^2>0$ by the negative discriminant, and give the bounds on $\rho$ by direct evaluation. Set $a=0.98(1+\rho)-p$ and $b=0.60(1+\rho)-q$. Both are positive. Since $(1+\rho)P-C_*$ vanishes at $u=1/2$,
\[
 \frac{(1+\rho)P-C_*}{u}
 =10\rho(1-8u^3)+a(u-4u^3)+b(u^2-2u^3).
\]
All three terms are strictly positive for $0<u<1/2$.
\end{proof}
At the precision of \eqref{printed}, the corrected polynomial $R=10u+0.98u^2+0.56u^3+0.53u^4$ gives $5.348125$ at $\alpha=5$, compared with $5.348729$ for $C_*$ and $5.328750$ for $P$. Since $R-P=u^3(39u-4)/100$, the ordering of $R$ and $P$ reverses at $\alpha=40/39$.

\subhead{Numerical comparison}
We integrated the Gaussian form of \eqref{int} and solved the stationary equations, first at $w=1$ and then allowing both frequencies to vary as in \cite{S}. The last two columns give absolute percentage errors relative to the two-parameter value $B_2$.
\begin{center}
\begin{tabular}{crrrrrr}
\toprule
$\alpha$ & $P$ & $C_*$ & Fixed $w=1$ & $B_2$ & $P$ error (\%) & $C_*$ error (\%)\\
\midrule
3&3.105534&3.107799&3.109744&3.133334&0.887&0.815\\
5&5.328750&5.348729&5.384294&5.440144&2.048&1.680\\
\bottomrule
\end{tabular}
\end{center}
At both points, varying $w$ has the larger effect. Feynman recommended numerical integration near $\alpha=5$ for accuracy better than three percent \cite[p.~664]{F}. Both polynomials satisfy that tolerance at $5$ against either reference. Against the fixed-$w=1$ reference on $\alpha=0.01,0.02,\ldots,5$, $C_*$ is closer than $P$ at all 500 points and $R$ at 398 (from $\alpha=1.03$). The printed frequency is closer than the corrected cubic at 430. These are numerical comparisons without certified quadrature or finite-coupling global optimality.

\subhead{Scope}
The preprint of \cite{M} cites (7) in its Fig.~1 caption, whereas the published caption cites (46). The printed formula alone cannot establish which values entered that plot. The classification in Fig.~3 of \cite{M} uses coupling and radius, both unchanged by replacing (39). The correction also leaves the two-parameter theory and the separate perturbation series of the Fr\"ohlich Hamiltonian \cite{DS} intact. To our knowledge this is the first explicit identification of all four discrepancies in \eqref{printed} together.

\subhead{Formal verification}
\leanarchive\ Its 33 modules, checked with Lean 4.37.1, verify the expansions from the integrals, the trial bounds, the digit tests and the sharp relative change. The theorem \texttt{DegreeFour.coefficient} proves Corollary~\ref{degree} for the exact energy coefficient. The build uses only standard axioms and contains no admissions. The reference solver, rounded grid comparison, two-parameter values and volume estimate are numerical experiments. Source ID \texttt{5f0abddbaa0f4141}.
\subhead{Use of AI tools} The author directed and reviewed the work and takes full responsibility for it. Tools from Orchestration AI, Anthropic, OpenAI and Orly AI assisted with proofs, literature searches, computation and drafting.

\end{document}